\documentclass[11pt]{amsart}
\usepackage[a4paper,margin=29mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Reduction of the Gorenstein symmetry conjecture to finite prime fields},
pdfauthor={Qiyue Tang}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\DeclareMathOperator{\pd}{pd}
\DeclareMathOperator{\id}{id}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Ext}{Ext}
\DeclareMathOperator{\Tor}{Tor}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\per}{per}
\newcommand{\op}{\mathrm{op}}
\newcommand{\Fp}{\mathbb F_p}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Dcal}{\mathcal D}
\title[Reduction of the Gorenstein symmetry conjecture]{Reduction of the Gorenstein symmetry conjecture to finite prime fields}
\author{Qiyue Tang}
\address{Zhili College, Tsinghua University, Beijing 100084, China}
\email{tangqy24@mails.tsinghua.edu.cn}
\date{30 November 2026}
\begin{document}
\begin{abstract}
We reduce the Gorenstein symmetry conjecture for Artin algebras to
finite-dimensional algebras over finite prime fields.
A counterexample over a field of characteristic zero yields
counterexamples of one fixed dimension over every prime field
outside a finite set.
\end{abstract}
\maketitle

\section{Introduction}

All rings and algebras are nonzero, associative, and unital.
Coefficient rings are commutative and act centrally, and ring maps
preserve the identity. An \emph{Artin algebra} is an algebra finite
as a module over a commutative Artinian ring. A \emph{finite ring}
has a finite underlying set. For an Artin algebra \(A\), let
\({}_AA\) and \(A_A\) denote its left and right regular modules.
We take injective dimensions in the corresponding categories of all
unital modules.

The Gorenstein symmetry conjecture asserts that
\begin{equation}\label{eq:gsc}
 \id({}_AA)<\infty
 \quad\Longleftrightarrow\quad
 \id(A_A)<\infty.
\end{equation}
When both dimensions are finite, they are equal. This equality
goes back to Zaks \cite{Zaks}; a proof in the setting used here is
included in Sections~\ref{sec:certificate}, \ref{sec:dvr}, and
\ref{sec:artin}.
The finiteness question appears in Auslander and Reiten's study
of contravariantly finite subcategories and Gorenstein Artin
algebras \cite[p.~150]{AR}.
Hoshino \cite[Introduction]{Hoshino} studies the remaining
finiteness question for Artinian rings and discusses the
self-injective and representation-finite cases. His corollary to
Theorem~A gives the equivalence of the two inequalities
\(\id({}_AA)\le1\) and \(\id(A_A)\le1\).
Auslander, Reiten, and Smal\o{} record \eqref{eq:gsc} as
Conjecture~(13) in their list of homological conjectures for Artin
algebras \cite[pp.~409--410]{ARS}, together with its implication
from the finitistic dimension conjecture. Thus a counterexample to
\eqref{eq:gsc} consists of an algebra for which precisely one of
the two regular injective dimensions is finite.

Several reductions use the structure of module and derived
categories. Qin and Han \cite[Section~5]{HQ} reduce the conjecture
for finite-dimensional algebras to \(2\)-derived-simple algebras,
whose derived categories admit no nontrivial \(2\)-recollement by
derived categories of algebras. The additional adjoints in a
\(2\)-recollement control the bounded projective and injective
subcategories. Zhang \cite[arXiv version, Theorem~3.2]{Zhang} proves invariance
under excellent extensions; finite separable extensions of the
coefficient field occur among his examples
\cite[arXiv version, Example~2.2(3)]{Zhang}.
Han, Qin, and Wang \cite[Theorem~3]{HQW} prove invariance under
an essentially surjective eventually homological isomorphism
between bounded derived categories of finite-dimensional algebras.
Here essential surjectivity concerns all objects of the target
category, and the eventual Hom isomorphisms are required in all
sufficiently large degrees for each pair of objects.

Reduction of the coefficient ring presents a different issue.
For the finitistic dimension conjecture, Igusa
\cite[Theorem~5.1]{Igusa} compares, in a fixed characteristic and
with a fixed bound on Loewy length, algebras over the algebraic
closure of the prime field with algebras over finite fields.
For Gorenstein symmetry, a counterexample can be recorded by
finite homological data: a finite projective resolution of one
dual regular module and a nonzero Ext group of the other dual
in a degree larger than the first resolution. These data survive
suitable changes of coefficients.

For a prime \(p\), write \(\Fp=\Z/p\Z\).

\begin{theorem}\label{thm:artin}
The following statements are equivalent.
\begin{enumerate}
\item Every Artin algebra satisfies the Gorenstein symmetry conjecture.
\item Every finite ring satisfies the Gorenstein symmetry conjecture.
\item Every finite-dimensional algebra over every field satisfies the
Gorenstein symmetry conjecture.
\item For every prime \(p\), every finite-dimensional \(\Fp\)-algebra
satisfies the Gorenstein symmetry conjecture.
\end{enumerate}
More precisely, an Artin algebra \(A\) with
\(\id({}_AA)<\infty\) and \(\id(A_A)=\infty\) yields a
finite-dimensional \(\Fp\)-algebra \(C\), for some prime \(p\),
with \(\id({}_CC)<\infty\) and \(\id(C_C)=\infty\).
If the center of \(A\) is local with residue characteristic
\(p>0\), this prime can be taken to be \(p\).
\end{theorem}

The proof first passes to a factor with local center. In equal
characteristic, a coefficient field makes this factor a
finite-dimensional algebra over a field. In unequal characteristic,
Cohen's structure theorem supplies a central map from a complete
discrete valuation ring. Derived reduction over that ring produces
a differential graded algebra with cohomology in degrees \(-1\)
and \(0\). We construct an ordinary finite-dimensional algebra
which preserves the perfection of its dual on each side. The
construction glues the differential graded algebra to the ground
field along its dual and takes a tilting object obtained from a
single triangle. Keller's derived Morita theorem
\cite[Sections~8.2 and~9.2]{Keller} then gives the ordinary algebra.

For algebras already defined over a field, specialization retains
the finite numerical dimension.

\begin{theorem}\label{thm:main}
Let \(A\) be an \(n\)-dimensional algebra over a field \(k\), with
\[
 \id({}_AA)=d<\infty,\qquad \id(A_A)=\infty.
\]
There is an \(n\)-dimensional algebra \(B\) over a finite field
\(F\) such that
\[
 \id({}_BB)=d,\qquad \id(B_B)=\infty.
\]
If \(k\) has characteristic \(p>0\), the field \(F\) can be
chosen of characteristic \(p\). Consequently, for a fixed prime
\(p\), the conjecture for all fields of characteristic \(p\)
is equivalent to the conjecture for \(\Fp\).
\end{theorem}

Restriction of scalars from \(F\) to its prime field leaves the
underlying ring and both injective dimensions unchanged; it
multiplies vector-space dimension by \([F:\Fp]\).
In characteristic zero, the specialization has the following
uniform form. For a positive integer \(N\), let \(\Z[1/N]\)
be the subring of \(\Q\) obtained by inverting \(N\).

\begin{theorem}\label{thm:charzero}
Suppose that \(k\) has characteristic zero and that a
finite-dimensional \(k\)-algebra \(A\) satisfies
\[
 \id({}_AA)=d<\infty,\qquad \id(A_A)=\infty.
\]
There exist positive integers \(m,N\) and a unital
\(\Z[1/N]\)-algebra \(\mathcal C\), free of rank \(m\).
Put \(\mathcal C_{\Q}=\mathcal C\otimes_{\Z[1/N]}\Q\) and,
for each prime \(p\nmid N\),
\(\mathcal C_p=\mathcal C\otimes_{\Z[1/N]}\Fp\). Then
\[
\begin{aligned}
 \id({}_{\mathcal C_{\Q}}\mathcal C_{\Q})&=d,
 &\id((\mathcal C_{\Q})_{\mathcal C_{\Q}})&=\infty,\\
 \id({}_{\mathcal C_p}\mathcal C_p)&=d,
 &\id((\mathcal C_p)_{\mathcal C_p})&=\infty
 \qquad(p\nmid N).
\end{aligned}
\]
In particular, all the algebras \(\mathcal C_p\) have dimension
\(m\) over their prime fields.
\end{theorem}

The construction over a discrete valuation ring has a separate dimension
formula.

\begin{theorem}\label{thm:dvr-main}
Let \(O\) be a discrete valuation ring with uniformizer \(\pi\)
and residue field \(k\). Let \(A\) be a nonzero unital
\(O\)-algebra of finite length as an \(O\)-module, and put
\(g=\dim_k(A/\pi A)\).
There is an ordinary finite-dimensional \(k\)-algebra \(C\)
of dimension \((g+1)^2\) such that
\[
\begin{aligned}
 \id({}_AA)<\infty&\quad\Longleftrightarrow\quad
                    \id({}_CC)<\infty,\\
 \id(A_A)<\infty&\quad\Longleftrightarrow\quad
                    \id(C_C)<\infty.
\end{aligned}
\]
\end{theorem}

Sections~\ref{sec:certificate}--\ref{sec:zero} prove the field
specialization results. Section~\ref{sec:ordinary} constructs the
ordinary algebra from a differential graded algebra with
cohomology in two degrees. Section~\ref{sec:dvr} applies it to
derived reduction over a discrete valuation ring.
Section~\ref{sec:artin} proves Theorem~\ref{thm:artin} and gives
a semidecision procedure for failure of the conjecture.

\section{Finite homological certificates}\label{sec:certificate}

In Sections~\ref{sec:certificate}--\ref{sec:zero}, all modules
used in constructions are finite-dimensional over the indicated field. We write \(\pd_A M\) and \(\Ext_A^j(M,S)\) for
left \(A\)-modules; right modules are regarded as left modules over
the opposite algebra \(A^\op\), whose multiplication is reversed.
Projective and injective dimensions are the least lengths of projective
and injective resolutions, respectively, or infinity if no finite
resolution exists. We assign both dimensions zero to the zero module.
For \(j\ge0\),
\(\Ext_A^j(M,S)\) is the degree-\(j\) cohomology of
\(\Hom_A(P_\bullet,S)\) for a projective resolution \(P_\bullet\) of \(M\);
in particular \(\Ext_A^0(M,S)=\Hom_A(M,S)\).

For a finite-dimensional vector space \(V\), set \(D_kV=\Hom_k(V,k)\).
For a left module \(X\), its dual is a right module with
\((\lambda a)(x)=\lambda(ax)\); for a right module \(X\), its dual
is a left module with \((a\lambda)(x)=\lambda(xa)\), where
\(a\in A\), \(x\in X\), and \(\lambda\in D_kX\).
The dual of the regular module is an \(A\)-bimodule with action
\begin{equation}\label{eq:dual}
 (a\lambda b)(x)=\lambda(bxa)
 \qquad(a,b,x\in A,\ \lambda\in D_kA).
\end{equation}
For any left \(A\)-module \(X\), evaluation at \(1\in A\) gives
\[
 \Hom_A(X,D_kA)\cong\Hom_k(X,k),\qquad
 f\longmapsto\bigl(x\longmapsto f(x)(1)\bigr).
\]
The inverse sends a linear functional \(\ell:X\to k\) to the map
\(x\mapsto(a\mapsto\ell(ax))\). This map is \(A\)-linear by
\eqref{eq:dual}. Since vector-space duality is exact, \(D_kA\) is
injective in the category of all left modules. The right-handed
statement follows by replacing \(A\) by \(A^\op\).

Every finite left module \(X\) embeds into a finite direct sum of
copies of \(D_kA\): dualize a finite free right-module surjection
onto \(D_kX\) and identify \(D_kD_kX\) with \(X\) by evaluation.
Repeating this construction on the finite cokernels gives an
injective resolution with finite terms. A finite injective module
is a direct summand of such a finite sum, and its dual is therefore
projective. Conversely, the dual of a finite projective module is
a direct summand of a finite sum of copies of \(D_kA\), hence injective.
If \(\id_A X\le d\) in the full module category, dimension shifting
along this resolution makes its \(d\)-th cokernel injective:
its first Ext against any module is \(\Ext_A^{d+1}(-,X)=0\).
Here the zeroth cokernel means \(X\) itself. Dualizing the resulting
finite resolution, and conversely dualizing finite projective
resolutions, proves
\begin{equation}\label{eq:dimensions}
 \id({}_A A)=\pd_{A^\op}(D_kA),\qquad
 \id(A_A)=\pd_A(D_kA).
\end{equation}
Finite projective resolutions can be taken with finite terms:
successive finite free surjections have finite kernels, and the
kernel at the projective-dimension bound is projective by dimension
shifting.

\begin{lemma}\label{lem:top}
If a nonzero finite-dimensional left \(A\)-module \(M\) has
\(\pd_A M=e<\infty\), then \(\Ext_A^e(M,A)\ne0\).
\end{lemma}
\begin{proof}
For \(e=0\), choose a positive integer \(t\) and embed the nonzero
projective module \(M\) as a direct summand of \(A^t\).
At least one coordinate map \(M\to A\) is nonzero.
For \(e>0\), take a projective resolution of length \(e\) with finite
terms, and write \(u:P_e\to P_{e-1}\) for its first map.
Choose a positive integer \(t\) and \(A\)-linear maps \(\iota:P_e\to A^t\) and
\(\pi:A^t\to P_e\) with \(\pi\iota=1\).
If \(\Ext_A^e(M,A)=0\), every coordinate of \(\iota\) extends across
\(u\). The extensions form a map \(g:P_{e-1}\to A^t\) satisfying
\(gu=\iota\). Thus \((\pi g)u=1\), so \(u\) is a split monomorphism.
Write \(P_{e-1}=u(P_e)\oplus Q\). The next differential vanishes on
\(u(P_e)\), and its restriction to the projective summand \(Q\) is
injective onto the same image, by exactness. Replacing the first two
terms by \(Q\) gives a resolution of length \(e-1\), a contradiction.
\end{proof}

\begin{lemma}\label{lem:gap}
Let \(d\ge0\) be an integer. If \(\id({}_A A)\le d\), every
finite-dimensional left \(A\)-module of finite projective dimension
has projective dimension at most \(d\). Consequently,
\[
 \id({}_A A)\le d<\pd_A(D_kA)
 \quad\Longrightarrow\quad \id(A_A)=\infty.
\]
\end{lemma}
\begin{proof}
For a nonzero module of finite projective dimension \(e\),
Lemma~\ref{lem:top} gives a nonzero \(\Ext_A^e(M,A)\).
The assumed injective dimension forces \(e\le d\).
Apply this to \(D_kA\) if its left projective dimension is finite,
and then use \eqref{eq:dimensions}.
\end{proof}

In particular, if both regular injective dimensions are finite,
Lemma~\ref{lem:gap} and its opposite-algebra version bound each by the
other. This proves the equality used in the introduction.

\begin{lemma}\label{lem:witness}
Let \(d\ge0\) be an integer. If \(M\) is a finite-dimensional left
\(A\)-module and \(\pd_A M>d\), there is a
simple left \(A\)-module \(S\) with
\(\Ext_A^{d+1}(M,S)\ne0\). One can choose \(\dim_k S\le\dim_k A\).
\end{lemma}
\begin{proof}
Starting from \(\Omega^0M=M\), choose finite free surjections
\(F_j\to\Omega^jM\) and define \(\Omega^{j+1}M\) to be their kernels,
for \(0\le j<d\). Thus
\(0\to\Omega^{j+1}M\to F_j\to\Omega^jM\to0\) is exact.
For any left \(A\)-module \(T\), the long exact Ext sequence gives
\[
 \Ext_A^i(\Omega^{j+1}M,T)
 \cong\Ext_A^{i+1}(\Omega^jM,T)\qquad(i\ge1)
\]
because \(F_j\) is projective.
The module \(\Omega^dM\) is nonprojective, since otherwise this
sequence would give a projective resolution of \(M\) of length \(d\).
Choose a finite free surjection \(F\to\Omega^dM\) with kernel \(T\).
It does not split, so
\(\Ext_A^1(\Omega^dM,T)\ne0\): in the long exact sequence obtained
by applying \(\Hom_A(\Omega^dM,-)\), the connecting map sends the
identity to zero exactly when it lifts to \(F\).
Iterating the displayed isomorphism gives
\(\Ext_A^{d+1}(M,T)\ne0\), also for \(d=0\).

The finite module \(T\) has a composition series, obtained by taking
maximal proper submodules until the dimension reaches zero.
If \(\Ext_A^{d+1}(M,S)=0\) for every simple factor \(S\) of this
series, the long exact sequence in the second variable, applied
successively to its short exact sequences, would give
\(\Ext_A^{d+1}(M,T)=0\). Some simple factor therefore has the
required nonvanishing. For any nonzero \(s\in S\), the map
\(A\to S\), \(a\mapsto as\), is surjective, proving the dimension bound.
\end{proof}

For an integer \(d\ge0\), an algebra with left self-injective dimension at most
\(d\) and right self-injective dimension infinite is characterized by
two finite pieces of homological data:
\begin{equation}\label{eq:certificate}
\begin{gathered}
 0\longrightarrow P_d\longrightarrow\cdots\longrightarrow P_0
 \longrightarrow (D_kA)_A\longrightarrow0
 \quad\text{with each \(P_i\) projective},\\
 \Ext_A^{d+1}(D_kA,S)\ne0
 \quad\text{for some finite-dimensional left module \(S\)}.
\end{gathered}
\end{equation}
Existence follows from \eqref{eq:dimensions} and
Lemma~\ref{lem:witness}; sufficiency follows from Lemma~\ref{lem:gap}.
To preserve an exact finite value \(d>0\), we will also retain
\begin{equation}\label{eq:exact}
 \Ext_{A^\op}^{d}(D_kA,A)\ne0,
\end{equation}
which follows from Lemma~\ref{lem:top} applied over \(A^\op\).

\section{Specialization of the certificates}\label{sec:model}

We first describe the finite linear algebra used to preserve the Ext
conditions. For finite-dimensional left modules \(M,S\), the
unnormalized bar resolution has terms
\[
 B_j=A\otimes_k A^{\otimes_k j}\otimes_k M\quad(j\ge0),
 \qquad B_{-1}=M.
\]
The initial factor carries the left \(A\)-action, and
\(A^{\otimes_k0}=k\). The augmentation
\(\partial_0:B_0\to M\) is \(a_0\otimes m\mapsto a_0m\).
For \(j\ge1\), \(a_0,\ldots,a_j\in A\), and \(m\in M\), the differential
\(\partial_j:B_j\to B_{j-1}\) is
\begin{align*}
 \partial_j(a_0\otimes\cdots\otimes a_j\otimes m)
 &=\sum_{i=0}^{j-1}(-1)^i
 a_0\otimes\cdots\otimes a_i a_{i+1}\otimes\cdots
 \otimes a_j\otimes m\\
 &\quad+(-1)^j a_0\otimes\cdots\otimes a_{j-1}\otimes a_jm.
\end{align*}
For \(j\ge2\), the terms of \(\partial_{j-1}\partial_j\) pair
according to two original positions \(i<\ell\), where
\(0\le i<\ell\le j\). Multiplying first at \(\ell\) and then at
\(i\) has sign \((-1)^{i+\ell}\); multiplying first at \(i\) and
then at \(\ell-1\) has sign \((-1)^{i+\ell-1}\). The tensors agree
by associativity, including the last module action, so they cancel.
At the augmentation,
\(\partial_0\partial_1(a_0\otimes a_1\otimes m)
=(a_0a_1)m-a_0(a_1m)=0\).

Define \(k\)-linear maps \(h_j:B_j\to B_{j+1}\) by
\(h_j(x)=1\otimes x\), for \(j\ge-1\). For \(j\ge0\), the first
term of \(\partial_{j+1}(1\otimes x)\) is \(x\). Each remaining
term is \(1\) tensored with a term of \(\partial_jx\), with its sign
reversed. Hence
\[
 \partial_{j+1}h_j(x)=x-h_{j-1}\partial_j(x),\qquad
 \partial_0h_{-1}(m)=m.
\]
These identities give exactness: if \(\partial_jx=0\), then
\(x=\partial_{j+1}h_j(x)\), and the augmentation is surjective.
Each \(B_j\) is a finite free left \(A\)-module, with a basis coming
from a \(k\)-basis of \(A^{\otimes_k j}\otimes_k M\).
Thus \(B_\bullet\) is a projective resolution.

Applying \(\Hom_A(-,S)\) identifies its cochains with
\[
 C^j=\Hom_k(A^{\otimes_k j}\otimes_k M,S)\quad(j\ge0).
\]
The identification sends an \(A\)-linear map to its restriction to
\(1\otimes A^{\otimes_k j}\otimes_k M\); its inverse sends \(c\) to
\(a_0\otimes v\mapsto a_0c(v)\).
For \(c\in C^j\), its differential \(\delta^j:C^j\to C^{j+1}\) is
\begin{align}\label{eq:bar}
 (\delta^jc)(a_1,\ldots,a_{j+1},m)
 &=a_1c(a_2,\ldots,a_{j+1},m)\notag\\
 &\quad+\sum_{i=1}^j(-1)^i
 c(a_1,\ldots,a_i a_{i+1},\ldots,a_{j+1},m)\notag\\
 &\quad+(-1)^{j+1}c(a_1,\ldots,a_j,a_{j+1}m).
\end{align}
For \(j=0\) the sum is empty, so
\((\delta^0c)(a,m)=ac(m)-c(am)\).
For an integer \(q\ge0\), we use
\(H^q(C^\bullet)=\ker\delta^q/\im\delta^{q-1}\), with
\(\delta^{-1}=0\). It equals \(\Ext_A^q(M,S)\).
In fixed bases, all these matrices have entries given by integer
polynomials in the multiplication and action coefficients.

\begin{lemma}\label{lem:nonzero}
Let \(q\ge1\) be an integer, let \(R\) be a subring of a field \(k\),
and let \(C^{q-1}_R\to C^q_R\to C^{q+1}_R\) be a complex of finite free
\(R\)-modules. If its degree-\(q\) cohomology after
tensoring with \(k\) is nonzero, the same holds after tensoring with
any field \(F\) along a unital map \(R\to F\).
\end{lemma}
\begin{proof}
Let \(r,s\) be the ranks over \(k\) of the incoming and outgoing
differentials. Every minor of size \(r+1\), respectively \(s+1\),
is zero in \(k\), and therefore zero in \(R\).
The corresponding ranks over \(F\) are at most \(r,s\).
Here \(\rank_R C^q_R\) is the number of elements in a free basis
of the middle term. The complex identity remains valid over \(F\),
so the incoming image lies in the outgoing kernel. Rank--nullity gives
\begin{align*}
 \dim_F H^q(C^\bullet_R\otimes_R F)
 &\ge \rank_R C^q_R-r-s\\
 &=\dim_k H^q(C^\bullet_R\otimes_R k)>0.\qedhere
\end{align*}
\end{proof}

\begin{theorem}\label{thm:model}
Let \(A\) be an \(n\)-dimensional algebra over a field \(k\), and suppose
\[
 \id({}_A A)=d<\infty,\qquad \id(A_A)=\infty.
\]
There exist a subring \(R\subset k\), finitely generated as a unital
ring, and an \(R\)-algebra \(A_R\), free of rank \(n\), such that
\(A_R\otimes_R k\cong A\) and, for every unital map \(R\to F\) to a
field, the fiber \(A_F=A_R\otimes_R F\) satisfies
\[
 \dim_F A_F=n,\qquad
 \id({}_{A_F}A_F)=d,\qquad \id((A_F)_{A_F})=\infty.
\]
\end{theorem}
\begin{proof}
Fix a basis \(a_1=1,a_2,\ldots,a_n\) of \(A\).
Choose the resolution and the module \(S\) in
\eqref{eq:certificate}, and fix vector-space bases for the \(P_i\)
and \(S\), and use the dual basis to \(a_1,\ldots,a_n\) for
\(D_kA\). For every \(0\le i\le d\), choose a nonnegative integer
\(t_i\) and right \(A\)-linear maps
\begin{equation}\label{eq:split}
 P_i\xrightarrow{\iota_i}A^{t_i}
 \xrightarrow{\pi_i}P_i,\qquad \pi_i\iota_i=1_{P_i}.
\end{equation}

Regard the augmented resolution as a finite complex of vector spaces.
Write \(P_{-1}=D_kA\) and set \(P_i=0\) for \(i<-1\) or \(i>d\).
Let \(\partial_i:P_i\to P_{i-1}\)
be its maps for \(0\le i\le d\), and set
\(\partial_{-1}=0\) and \(\partial_{d+1}=0\).
Its exactness gives \(k\)-linear maps
\(h_i:P_i\to P_{i+1}\) for \(-1\le i<d\) such that
\begin{equation}\label{eq:contraction}
 \partial_{i+1}h_i+h_{i-1}\partial_i=1_{P_i}
 \qquad(-1\le i\le d).
\end{equation}
The maps outside the specified range are zero. To construct \(h_i\),
choose a complement to \(\ker\partial_i\) in \(P_i\).
Exactness identifies this complement, by \(\partial_i\), with
\(\ker\partial_{i-1}\). Define \(h_{i-1}\) on that kernel by the
inverse and set it to zero on the chosen complement. On each of the
two summands of \(P_i\), one of the two terms in
\eqref{eq:contraction} is the identity and the other is zero.
At the endpoints this reads
\(\partial_0h_{-1}=1_{D_kA}\) and
\(h_{d-1}\partial_d=1_{P_d}\).

Let \(R\) be the unital subring of \(k\) generated by the following
finite set of entries: the multiplication table of \(A\), the action
matrices of the \(P_i\) and \(S\), and the matrices of
\(\partial_i,\iota_i,\pi_i,h_i\).
On the free \(R\)-module with basis \(a_1,\ldots,a_n\), define
\(A_R\) using this multiplication table.
Replace each chosen vector space by the free \(R\)-module on its
basis, with actions and maps given by the selected matrices.
Associativity, unit laws, module laws, module linearity of
\(\partial_i,\iota_i,\pi_i\),
and the equations \(\partial_i\partial_{i+1}=0\),
\eqref{eq:split}, and \eqref{eq:contraction} are polynomial
identities in these entries with integer coefficients.
They hold over \(R\), since \(R\hookrightarrow k\) is injective.
The first basis vector of \(A_R\) is its identity, and every field
fiber is nonzero of dimension \(n\).

Define \(D_RA_R=\Hom_R(A_R,R)\) with the action
\eqref{eq:dual}. Its action matrices come from the multiplication table.
The finite free dual basis gives, for every \(R\to F\), an isomorphism
of \(A_F\)-bimodules
\begin{equation}\label{eq:dualbase}
 (D_RA_R)\otimes_R F\cong D_F(A_R\otimes_R F).
\end{equation}
This isomorphism sends \(\lambda\otimes u\) to
\(a\otimes v\mapsto uv\lambda(a)\), where \(\lambda(a)\) is mapped
from \(R\) to \(F\). The dual bases show that it is bijective, and
\eqref{eq:dual} shows compatibility with both actions.
Use \(D_RA_R\) as the augmentation term of the model.
Equations \eqref{eq:split} make each specialized \(P_i\) a direct
summand of a finite free right \(A_F\)-module.
Equations \eqref{eq:contraction} make the specialized augmented
complex exact as a complex of \(F\)-vector spaces, hence also as a
complex of \(A_F\)-modules. Therefore
\begin{equation}\label{eq:upperfiber}
 \pd_{A_F^\op}(D_FA_F)\le d.
\end{equation}

Let \(S_R\) be the free \(R\)-module with the fixed basis and action
matrices of \(S\). Apply the bar construction over \(R\) to the
left \(A_R\)-modules \(D_RA_R,S_R\).
Each cochain term is finite free over \(R\).
After tensoring with any field, it is the bar cochain complex of the
corresponding fiber modules, by the fixed bases and
\eqref{eq:dualbase}. Lemma~\ref{lem:nonzero} in degree \(d+1\) gives
\[
 \Ext_{A_F}^{d+1}(D_FA_F,S_R\otimes_R F)\ne0.
\]
Together with \eqref{eq:upperfiber}, Lemma~\ref{lem:gap} implies
\(\id((A_F)_{A_F})=\infty\).

If \(d>0\), apply the bar construction over \(A_R^\op\) with source
\(D_RA_R\) and target \(A_R\). Equation~\eqref{eq:exact} and
Lemma~\ref{lem:nonzero} imply
\(\Ext_{A_F^\op}^{d}(D_FA_F,A_F)\ne0\).
Thus \eqref{eq:upperfiber} is an equality.
If \(d=0\), it is already an equality because the dual module is
nonzero. Finally \eqref{eq:dimensions} gives the asserted left
injective dimension.
\end{proof}

\section{Finite fields and prime fields}\label{sec:fields}

The first assertion below is the weak Nullstellensatz of
Zariski \cite[Section~1, assertion H3]{Zariski}.
An element is integral over a commutative ring if it satisfies a
monic polynomial with coefficients in that ring.

\begin{lemma}\label{lem:residue}
A field finitely generated as an algebra over a field is a finite
field extension. A field finitely generated as a unital ring is finite.
\end{lemma}
\begin{proof}
First, if a field is integral over a subring, that subring is a field.
Indeed, for a nonzero element \(x\) of the subring, multiply a monic
relation of degree \(e\ge1\) for \(x^{-1}\) by \(x^{e-1}\).
The resulting equation expresses \(x^{-1}\) in the subring.

Let \(k\) be a field and \(E=k[c_1,\ldots,c_t]\) a field generated by
\(t\ge0\) elements as a \(k\)-algebra. After reordering the generators,
let \(c_1,\ldots,c_r\) be a maximal algebraically independent subset
over \(k\), where \(0\le r\le t\). Here
\(k(c_1,\ldots,c_r)\) is the fraction field of the polynomial ring
\(k[c_1,\ldots,c_r]\); both rings mean \(k\) when \(r=0\).
Each remaining generator is algebraic over this fraction field:
a polynomial dependence on \(c_1,\ldots,c_r,c_i\) gives a nonzero
polynomial in \(c_i\), since the first \(r\) elements are independent.
Clearing the denominators of
their monic equations gives a nonzero
\(f\in k[c_1,\ldots,c_r]\) such that these generators are integral
over \(k[c_1,\ldots,c_r,1/f]\).
If these equations have degrees \(e_i\ge1\), for \(r<i\le t\),
their monomials \(\prod_{i=r+1}^{t}c_i^{a_i}\), with
\(0\le a_i<e_i\), span the resulting algebra over that subring.
An empty product is \(1\). Thus
\(E=k[c_1,\ldots,c_r,1/f][c_{r+1},\ldots,c_t]\) is a finite
module over that subring. To check integrality, take module generators
\(u_1=1,u_2,\ldots,u_s\), where \(s\ge1\), and \(x\in E\).
Write \(xu_i=\sum_{j=1}^s b_{ij}u_j\), with
\(b_{ij}\in k[c_1,\ldots,c_r,1/f]\).
Let \(B=(b_{ij})_{1\le i,j\le s}\) and let \(I_s\) be the identity matrix.
Then \((xI_s-B)(u_1,\ldots,u_s)^{\mathsf T}=0\), where the superscript
denotes transpose. Multiplication by the adjugate gives
\(\det(xI_s-B)u_i=0\) for every \(i\).
Since \(u_1=1\), the monic polynomial \(\det(TI_s-B)\) in the
indeterminate \(T\) vanishes at \(x\).
The first paragraph therefore makes
\(k[c_1,\ldots,c_r,1/f]\) a field.

If \(r>0\), choose a monic irreducible polynomial
\(g\in k[c_1]\) which does not divide \(f\).
Such a polynomial exists: \(k[c_1]\) has infinitely many monic
irreducibles, since a product of any finite list plus \(1\) has
an irreducible factor outside the list; only finitely many can
divide a nonzero coefficient of \(f\) when it is written as a
polynomial in \(c_2,\ldots,c_r\).
The ideal generated by \(g\) in \(k[c_1,\ldots,c_r]\) is prime,
because its quotient is a polynomial ring over the field
\(k[c_1]/(g)\). If \(g\) were invertible after adjoining \(1/f\),
then \(gh=f^j\) for some \(h\in k[c_1,\ldots,c_r]\) and \(j\ge0\),
contrary to primality and \(g\nmid f\).
Thus \(r=0\). The finitely many algebraic generators now give
\([E:k]<\infty\).

For the second assertion, in positive characteristic \(p\) the field is a
finite extension of \(\Fp\). In characteristic zero, write such a
field as \(E=\Z[c_1,\ldots,c_t]\). It is finitely generated over
\(\Q\), hence a number field. Choose \(N\ge1\) so that the
coefficients of the monic minimal polynomials of all the \(c_i\)
lie in \(\Z[1/N]\). Then
\(E=\Z[1/N][c_1,\ldots,c_t]\) is integral over \(\Z[1/N]\).
The first paragraph would make \(\Z[1/N]\) a field, whereas a prime
not dividing \(N\) is not invertible in this ring.
\end{proof}

Thus every maximal-ideal residue field of a nonzero finitely
generated unital commutative ring is finite.

\begin{proposition}\label{prop:finite}
Suppose \(\dim_k A=n\), \(\id({}_A A)=d<\infty\), and
\(\id(A_A)=\infty\). There is an \(n\)-dimensional algebra \(B\)
over a finite field \(F\) such that
\[
 \id({}_B B)=d,\qquad \id(B_B)=\infty.
\]
If \(k\) has positive characteristic \(p\), \(F\) can be chosen
of characteristic \(p\).
\end{proposition}
\begin{proof}
Take \(R,A_R\) from Theorem~\ref{thm:model} and a maximal ideal
\(\mathfrak m\) of \(R\).
The ring \(R\) is a nonzero finitely generated \(\Z\)-algebra,
so \(F=R/\mathfrak m\) is finite. The fiber
\(B=A_R\otimes_R F\) has the asserted dimensions.
In characteristic \(p\), \(R\) is an \(\Fp\)-algebra, and its
residue fields have characteristic \(p\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The finite-field assertion is Proposition~\ref{prop:finite}.
If \(F/\Fp\) is finite, restriction of scalars leaves the
underlying ring, its regular modules, and their injective dimensions
unchanged, and
\[
 \dim_{\Fp}B=[F:\Fp]\dim_F B.
\]
Thus a counterexample in characteristic \(p\) produces one over
\(\Fp\). The reverse implication follows because an
\(\Fp\)-algebra is already an algebra over a field of
characteristic \(p\).
\end{proof}

\section{Characteristic zero}
\label{sec:zero}

\begin{lemma}\label{lem:number}
Under the hypotheses of Theorem~\ref{thm:charzero}, with
\(n=\dim_k A\), there is a finite field extension \(L/\Q\) and an
\(n\)-dimensional \(L\)-algebra \(B\) with
\(\id({}_B B)=d\) and \(\id(B_B)=\infty\).
The same ring, viewed as a \(\Q\)-algebra, has dimension \(n[L:\Q]\)
and the same two injective dimensions.
\end{lemma}
\begin{proof}
The coefficient ring \(R\) from Theorem~\ref{thm:model} has
characteristic zero. Its localization \(R\otimes_{\Z}\Q\) is nonzero
and finitely generated over \(\Q\). A maximal ideal gives a residue
field \(L\) finite over \(\Q\) by the weak Nullstellensatz.
Apply Theorem~\ref{thm:model} to \(R\to L\).
Restriction of scalars to \(\Q\) changes dimension by the factor
\([L:\Q]\) and leaves the ring and its regular modules unchanged.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:charzero}]
Let \(C\) be the \(\Q\)-algebra obtained in Lemma~\ref{lem:number}
and put \(m=\dim_{\Q}C\).
Apply the construction of Theorem~\ref{thm:model} anew to \(C\),
using \(D_{\Q}C\). This gives a finite collection of rational matrix
entries for its multiplication, modules, resolution, splitting maps,
and vector-space contraction.
Choose a positive integer \(N\) divisible by every denominator.
All these entries lie in \(\Z[1/N]\).

The same matrices define a free rank-\(m\) algebra \(\mathcal C\)
over \(\Z[1/N]\). The splitting and contraction identities hold in
this ring, since it embeds in \(\Q\). All minors above the ranks of
the relevant bar differentials also vanish in this ring.
The proof of Theorem~\ref{thm:model} therefore applies to each map
\(\Z[1/N]\to\Fp\), for \(p\nmid N\), preserving both the finite value
\(d\) and the infinite opposite dimension.
The rational fiber recovers \(C\).
\end{proof}

The original dimension can instead be retained over finite extensions
of the prime fields. The next statement also bounds their degrees.

\begin{proposition}\label{prop:bounded}
Under the hypotheses of Theorem~\ref{thm:charzero}, let \(n=\dim_k A\).
There exist positive integers \(r,N\) such that for every prime
\(p\nmid N\) there are a finite extension \(F/\Fp\) with
\([F:\Fp]\le r\) and an \(n\)-dimensional \(F\)-algebra \(B_p\)
satisfying
\[
 \id({}_{B_p}B_p)=d,\qquad \id((B_p)_{B_p})=\infty.
\]
\end{proposition}
\begin{proof}
Take \(L,B\) as in Lemma~\ref{lem:number} and set \(r=[L:\Q]\).
Select all the finite matrix data for \(B\) used in the proof of
Theorem~\ref{thm:model}. Choose a \(\Q\)-basis
\(b_1=1,b_2,\ldots,b_r\) of \(L\).
There is a positive integer \(N\) such that the multiplication
coefficients of this basis and the coordinates of every selected
matrix entry belong to \(\Z[1/N]\).
Consequently
\[
 O=\bigoplus_{i=1}^r\Z[1/N]b_i\ \subset L
\]
is a subring containing every selected entry and free of rank \(r\)
over \(\Z[1/N]\). The identities and vanishing minors used in
Theorem~\ref{thm:model} hold in \(O\).

For \(p\nmid N\), the commutative algebra \(O/pO\) is nonzero of
dimension \(r\) over \(\Fp\). A maximal ideal of this finite algebra
has residue field \(F\) with \([F:\Fp]\le r\).
Specializing the selected \(O\)-model of \(B\) along \(O\to F\)
gives the required \(n\)-dimensional algebra.
\end{proof}

\begin{corollary}\label{cor:infinite}
If the Gorenstein symmetry conjecture holds for every finite-dimensional
\(\Fp\)-algebra for infinitely many primes \(p\), then it holds for
every finite-dimensional algebra over every field of characteristic zero.
\end{corollary}
\begin{proof}
A characteristic-zero counterexample, after taking the opposite
algebra if necessary, would give a counterexample over every \(\Fp\)
with \(p\nmid N\), by Theorem~\ref{thm:charzero}.
An infinite set of primes contains one not dividing \(N\).
\end{proof}

\section{Ordinary realization from two cohomology degrees}
\label{sec:ordinary}

Let \(k\) be a field. Differential graded algebras and modules are
cohomologically graded: the differential has degree \(1\), and
\(X[n]^i=X^{i+n}\), with differential \((-1)^n d_X\).
For a homogeneous element \(x\), write \(|x|\) for its degree.
The complex \(\Hom_R^\bullet(X,Y)\) consists of homogeneous
maps of right modules satisfying \(f(xa)=f(x)a\), with differential
\(d(f)=d_Yf-(-1)^{|f|}f d_X\).
For a differential graded algebra \(R\), write \(\Dcal(R)\) for the
derived category of right differential graded \(R\)-modules and
\(\per(R)\) for its smallest full triangulated subcategory containing
\(R_R\) and closed under direct summands. Its objects are called
\emph{perfect}. A full triangulated subcategory closed under direct
summands is called \emph{thick}. Left modules are viewed as right modules over the
graded opposite algebra \(R^\op\), whose multiplication on homogeneous
elements is \(a\cdot_\op b=(-1)^{|a||b|}ba\).
An algebra or module is \emph{proper} over \(k\) if its total
cohomology is finite-dimensional over \(k\).
We write \(D=\Hom_k(-,k)\) for the dual complex, so that
\[
 (DX)^i=\Hom_k(X^{-i},k),\qquad
 d_{DX}(\phi)=-(-1)^i\phi d_X\quad(\phi\in(DX)^i).
\]
The dual of the regular bimodule has the actions
\begin{equation}\label{eq:dg-right-dual}
 (\phi a)(b)=\phi(ab),\qquad
 (a\phi)(b)=(-1)^{|a|(|\phi|+|b|)}\phi(ba)
\end{equation}
for homogeneous elements. These actions satisfy the differential
graded module identities with the displayed dual differential.
Over a field duality is exact, and
\(H^i(DX)=D H^{-i}(X)\). The double-dual evaluation is the chain
map
\[
 \operatorname{ev}_X:X\longrightarrow D^2X,\qquad
 \operatorname{ev}_X(x)(\phi)=(-1)^{|x||\phi|}\phi(x).
\]
The formula is read on homogeneous elements, so a nonzero value has
\(|\phi|=-|x|\). On cohomology it induces the usual vector-space
bidual map with the displayed degree sign. It is therefore a
quasi-isomorphism for every proper complex. For a differential graded
module it respects the module structures dual to
\eqref{eq:dg-right-dual}.
All tensor products and Hom functors carrying the symbols
\(\mathbf L\) or \(\mathbf R\) are derived functors.

\begin{theorem}\label{thm:ordinary}
Let \(Q\) be a proper unital differential graded \(k\)-algebra such
that \(H^i(Q)=0\) for \(i\notin\{-1,0\}\) and \(H^0(Q)\ne0\).
Put
\[
 P=H^0(Q),\qquad L=H^{-1}(Q),\qquad
 g=\dim_k P,\qquad m=\dim_k L.
\]
There is a finite-dimensional unital \(k\)-algebra \(A\) of dimension
\(mg+2g+1\) such that
\begin{align}
 DQ\in\per(Q)&\quad\Longleftrightarrow\quad DA\in\per(A),
 \label{eq:ordinary-right}\\
 DQ\in\per(Q^\op)&\quad\Longleftrightarrow\quad DA\in\per(A^\op).
 \label{eq:ordinary-left}
\end{align}
In the first line the duals are right modules, and in the second
line they are left modules.
\end{theorem}

We first establish the two perfection comparisons used in the
construction.

\begin{lemma}\label{lem:dg-dual-invariance}
Let \(R\) and \(S\) be proper differential graded \(k\)-algebras.
A \(k\)-linear triangle equivalence
\(\per(R)\simeq\per(S)\) preserves each of the following conditions
separately:
\[
 DR\in\per(R),\qquad DR\in\per(R^\op).
\]
\end{lemma}
\begin{proof}
For \(X,Y\in\per(R)\), tensor--Hom duality gives a natural
isomorphism
\begin{equation}\label{eq:dg-serre-pairing}
 D\Hom_{\Dcal(R)}(X,Y)
 \cong
 \Hom_{\Dcal(R)}\bigl(Y,X\otimes_R^{\mathbf L}DR\bigr).
\end{equation}
For \(X=R\), this follows from
\(\mathbf R\Hom_R(Y,DR)\simeq DY\).
For a finite direct sum of shifts of \(R\), it follows by taking
the corresponding sums and shifts. The natural comparison of these
derived Hom complexes is compatible with cones and direct summands,
so it is a quasi-isomorphism for every perfect \(X\).
Taking degree-zero cohomology gives \eqref{eq:dg-serre-pairing}.
The Hom spaces in this formula are finite-dimensional: this holds
for the regular generator because \(R\) is proper, and is preserved
by the finite constructions defining perfect objects.

If \(DR\) is perfect as a right module, then
\(X\otimes_R^{\mathbf L}DR\) is perfect for every perfect \(X\).
Thus each functor
\[
 Y\longmapsto D\Hom_{\Dcal(R)}(X,Y),\qquad Y\in\per(R),
\]
is represented by an object of \(\per(R)\).
Conversely, suppose this representability holds, and take \(X=R\).
Let \(C\in\per(R)\) be a representative. Formula
\eqref{eq:dg-serre-pairing} gives natural isomorphisms
\[
 \Hom_{\Dcal(R)}(Y,C)
 \cong\Hom_{\Dcal(R)}(Y,DR)
 \qquad(Y\in\per(R)).
\]
Evaluate at \(Y=C\) and at \(1_C\) to obtain a morphism
\(c:C\to DR\). Naturality says that these isomorphisms are
postcomposition with \(c\). Taking \(Y=R[n]\), for all integers
\(n\), proves that \(c\) induces an isomorphism on every
cohomology group. Hence \(C\simeq DR\), and \(DR\) is perfect.
This characterizes the first condition using only the
\(k\)-linear category \(\per(R)\), and proves its invariance.

Projective duality gives a triangle equivalence
\[
 \mathbf R\Hom_R(-,R):
 \per(R)^\op\xrightarrow{\ \sim\ }\per(R^\op).
\]
Indeed, it sends the regular generator to the opposite regular
generator, and the projective bidual evaluation is an isomorphism
on the regular generator and therefore on its thick closure.
The analogous equivalence for \(S\) transports a given equivalence
\(\per(R)\simeq\per(S)\) to one between their left perfect
categories. Applying the first part there proves invariance of the
second condition.
\end{proof}

\begin{lemma}\label{lem:dg-triangular-dual}
Let \(Q\) be a proper differential graded \(k\)-algebra, put
\(M=DQ\) with its right \(Q\)-action, and form
\[
 T=\begin{pmatrix}Q&0\\M&k\end{pmatrix}.
\]
Then
\begin{align*}
 DT\in\per(T)&\quad\Longleftrightarrow\quad DQ\in\per(Q),\\
 DT\in\per(T^\op)&\quad\Longleftrightarrow\quad DQ\in\per(Q^\op).
\end{align*}
\end{lemma}
\begin{proof}
Let \(e,f\) be the diagonal idempotents corresponding to \(Q,k\),
respectively. A right \(T\)-module has coordinates
\((X,Y;\alpha)\), where \(X\) is a right \(Q\)-module, \(Y\)
is a \(k\)-complex, and
\(\alpha:Y\otimes_kM\to X\) is the action map. In particular,
\[
 eT=(Q,0),\qquad fT=(M,k;1_M).
\]
The module \((X,0)\) is perfect over \(T\) whenever \(X\) is
perfect over \(Q\), by induction through the bimodule \(eT\).
For the converse, consider the total-cone functor
\[
 (X,Y;\alpha)\longmapsto\operatorname{Cone}(\alpha)
 \quad\text{from }\Dcal(T)\text{ to }\Dcal(Q).
\]
It is defined on differential graded modules by the ordinary cone
complex. Taking this cone commutes with shifts and mapping cones,
using the usual sign on a shifted summand. Tensoring over \(k\)
preserves quasi-isomorphisms, so the cone construction does also.
It consequently descends to an exact functor on derived categories. It sends
\(eT\) to \(Q\) and \(fT\) to zero, so it sends perfect objects
to perfect objects. Its value on \((X,0)\) is \(X\). We have proved
\begin{equation}\label{eq:dg-old-right}
 (X,0)\in\per(T)\quad\Longleftrightarrow\quad X\in\per(Q).
\end{equation}

The right-module summands of \(DT\), obtained by dualizing the
left projectives, are
\[
 I_f=D(Tf)=(0,k),\qquad
 I_e=D(Te)=(DQ,DM).
\]
The structure map of \(I_e\) is induced by evaluation.
There is a short exact sequence of differential graded modules
\[
 0\longrightarrow(M,0)\longrightarrow fT
 \longrightarrow I_f\longrightarrow0.
\]
Since \(fT\) is perfect, \eqref{eq:dg-old-right} shows that
\(I_f\) is perfect exactly when \(M=DQ\) is perfect over \(Q\).
Consequently, perfection of \(DT\) implies perfection of \(DQ\).
Conversely, under that condition both \((DQ,0)\) and \(I_f\)
are perfect. The second dual summand fits into
\[
 0\longrightarrow(DQ,0)\longrightarrow I_e
 \longrightarrow(0,DM)\longrightarrow0.
\]
The complex \(DM\) is proper over \(k\), hence belongs to
\(\per(k)\). Applying \(Y\mapsto(0,Y)\) shows that \((0,DM)\)
belongs to the thick subcategory generated by \(I_f\). Thus
\(I_e\), and hence \(DT\), is perfect as a right module.

For left modules the coordinates are
\((X,Y;M\otimes_QX\to Y)\). Restriction to the \(Q\)-coordinate
\(Z\mapsto eZ\) sends the two left projectives
\[
 Te=(Q,M),\qquad Tf=(0,k)
\]
to \(Q\) and zero. It therefore sends perfect left \(T\)-modules
to perfect left \(Q\)-modules.
Let now \(Z\) be a proper left \(T\)-module with \(eZ\) perfect
over \(Q\). The counit
\[
 Te\otimes_Q^{\mathbf L}eZ\longrightarrow Z
\]
is an isomorphism on the \(Q\)-coordinate. Its source is perfect over
\(T\), and its \(k\)-coordinate is \(M\otimes_Q^{\mathbf L}eZ\).
This is proper over \(k\): tensoring the finite construction of
\(eZ\) from \(Q\) gives a finite construction from the proper
complex \(M\). The cone of the counit has an acyclic \(Q\)-coordinate
and a proper \(k\)-coordinate. Its submodule supported on the
\(k\)-coordinate is a quasi-isomorphism onto that cone, since the quotient
is its acyclic \(Q\)-coordinate. A proper complex supported there is
in the thick subcategory generated by \(Tf=(0,k)\). The cone is
therefore perfect, and so is \(Z\).
We have proved, for proper left \(T\)-modules,
\begin{equation}\label{eq:dg-old-left}
 Z\in\per(T^\op)\quad\Longleftrightarrow\quad
 eZ\in\per(Q^\op).
\end{equation}

The two left-module summands of \(DT\) are
\[
 D(eT)=(DQ,0),\qquad D(fT)=(DM,k).
\]
Their \(Q\)-coordinates are \(DQ\) and \(DM=D^2Q\), respectively.
Evaluation gives a quasi-isomorphism of left \(Q\)-modules
\(Q\to D^2Q\). Both summands are proper, so
\eqref{eq:dg-old-left} proves the asserted left-module equivalence.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:ordinary}]
Form \(T\) as in Lemma~\ref{lem:dg-triangular-dual}, and set
\(u=eT\), \(v=fT\). We use composition \(ab=a\circ b\).
The two representable modules give
\begin{equation}\label{eq:dg-corners}
 \begin{aligned}
 \mathbf R\Hom_T(u,u)&=Q,&
 \mathbf R\Hom_T(v,v)&=k,\\
 \mathbf R\Hom_T(u,v)&=DQ,&
 \mathbf R\Hom_T(v,u)&=0.
 \end{aligned}
\end{equation}
For example, evaluation at \(e\) identifies
\(\Hom_T^\bullet(eT,fT)\) with \(fTe=M\), and precomposition
by an endomorphism of \(eT\) gives the right \(Q\)-action on
\(M=DQ\). The other identities follow by evaluation at the
corresponding idempotent. Since the representables are summands of
the regular module, these Hom complexes compute derived Hom.
In particular,
\[
 \Hom_{\Dcal(T)}(u,v[n])=
 \begin{cases}
 DP,&n=0,\\
 DL,&n=1,\\
 0,&n\notin\{0,1\}.
 \end{cases}
\]

Choose a basis \(\varepsilon_1,\ldots,\varepsilon_m\) of \(DL\),
and represent these classes by a morphism
\(\varepsilon:u\to v^{\oplus m}[1]\). Complete it to a triangle
\begin{equation}\label{eq:dg-universal-extension}
 v^{\oplus m}\xrightarrow{a}W\xrightarrow{b}u
 \xrightarrow{\varepsilon}v^{\oplus m}[1].
\end{equation}
For \(m=0\), take \(W=u\). All Hom groups in the remainder of
the proof are in \(\Dcal(T)\).

Apply \(\Hom(v,-)\) to \eqref{eq:dg-universal-extension}.
The groups involving \(u\) vanish by \eqref{eq:dg-corners}, so
\begin{equation}\label{eq:dg-vw}
 \Hom(v,W[n])=
 \begin{cases}k^m,&n=0,\\0,&n\ne0.\end{cases}
\end{equation}
Applying \(\Hom(-,v[n])\) gives the exact sequence
\begin{align*}
 \Hom(v^{\oplus m},v[n-1])&\longrightarrow\Hom(u,v[n])
 \longrightarrow\Hom(W,v[n])\\
 &\longrightarrow\Hom(v^{\oplus m},v[n])
 \longrightarrow\Hom(u,v[n+1]).
\end{align*}
The connecting map between its nonzero end terms is
\[
 k^m=\Hom(v^{\oplus m},v)
 \longrightarrow\Hom(u,v[1])=DL,
 \qquad(c_j)_j\longmapsto\sum_j c_j\varepsilon_j.
\]
It is an isomorphism. At \(n=0,1\) the exact sequence therefore
gives \(DP\) and zero, respectively; at every other \(n\) the terms
immediately before and after \(\Hom(W,v[n])\) vanish. Hence
\begin{equation}\label{eq:dg-wv}
 \Hom(W,v[n])=
 \begin{cases}DP,&n=0,\\0,&n\ne0.\end{cases}
\end{equation}
The identification at \(n=0\) is precomposition with \(b\).
Applying \(\Hom(-,u[n])\) instead gives, again by
\eqref{eq:dg-corners}, isomorphisms
\begin{equation}\label{eq:dg-wu}
 H^n(Q)=\Hom(u,u[n])
 \xrightarrow{\ b^*\ }\Hom(W,u[n])
 \qquad(n\in\mathbb Z).
\end{equation}

Finally apply \(\Hom(W,-)\) to
\eqref{eq:dg-universal-extension}. Equations
\eqref{eq:dg-wv} and \eqref{eq:dg-wu} make all terms vanish
outside the following exact segment:
\begin{equation}\label{eq:dg-self-exact}
 \begin{aligned}
 0\longrightarrow\Hom(W,W[-1])\longrightarrow L
 &\xrightarrow{\delta}(DP)^m\longrightarrow\End(W)\\
 &\longrightarrow P\longrightarrow0.
 \end{aligned}
\end{equation}
In particular \(\Hom(W,W[n])=0\) for \(n\notin\{-1,0\}\).
We compute the map \(\delta\). Under
\eqref{eq:dg-wu}, an element \(x\in L\) is represented by
\(x b:W\to u[-1]\). The \(j\)-th component of its image is
\(\varepsilon_j[-1]x b\). Under the precomposition
identification in \eqref{eq:dg-wv}, this is the product
\(\varepsilon_jx\in H^0(DQ)=DP\). Formula
\eqref{eq:dg-right-dual} gives
\begin{equation}\label{eq:dg-unit-injection}
 \delta(x)_j(c)=\varepsilon_j(xc)
 \qquad(x\in L,\ c\in P,\ 1\le j\le m).
\end{equation}
Taking \(c=1_P\) gives \(\delta(x)_j(1_P)=\varepsilon_j(x)\).
The chosen functionals form a basis of \(DL\), so \(\delta\)
is injective. The exact segment \eqref{eq:dg-self-exact} now gives
\begin{equation}\label{eq:dg-tilting-vanishing}
 \Hom(W,W[n])=0\quad(n\ne0),\qquad
 \dim_k\End(W)=mg-m+g.
\end{equation}

Set \(G=W\oplus v\). It belongs to \(\per(T)\), and
\eqref{eq:dg-universal-extension} recovers \(u\) from \(W,v\).
Since \(T=u\oplus v\), the object \(G\) generates \(\per(T)\).
Equations \eqref{eq:dg-vw}, \eqref{eq:dg-wv}, and
\eqref{eq:dg-tilting-vanishing} show that
\(\Hom(G,G[n])=0\) for every \(n\ne0\). Thus \(G\) is a
tilting generator. Define the ordinary algebra
\[
 A=\End_{\Dcal(T)}(G).
\]
Its four matrix blocks give
\begin{equation}\label{eq:dg-ordinary-size}
 \dim_k A=(mg-m+g)+m+g+1=mg+2g+1.
\end{equation}

Represent \(W\) by the cone in
\eqref{eq:dg-universal-extension}, using cocycle representatives
for \(\varepsilon\), and use the resulting differential graded
module for \(G\). It is homotopically projective, meaning that
\(\Hom_T^\bullet(G,N)\) is acyclic for every acyclic module \(N\), because it is
obtained from representables by finite sums, shifts, and a cone.
Thus the differential graded endomorphism algebra
\(\Gamma=\Hom_T^\bullet(G,G)\) satisfies
\[
 H^n(\Gamma)=\Hom_{\Dcal(T)}(G,G[n]),\qquad H^0(\Gamma)=A.
\]
The evaluation bimodule \({}_\Gamma G_T\) yields adjoint functors
\[
 -\otimes_\Gamma^{\mathbf L}G
 \quad\text{and}\quad
 \mathbf R\Hom_T(G,-).
\]
They send \(\Gamma\) to \(G\) and \(G\) to \(\Gamma\).
The unit and counit are isomorphisms on these generators, hence on
their thick closures. Consequently they restrict to inverse
\(k\)-linear triangle equivalences
\(\per(\Gamma)\simeq\per(T)\).
This is the compact-generator construction of
\cite[Sections~8.2 and~9.2]{Keller}.

Define the differential graded subalgebra \(\Gamma_{\le0}\) by
\[
 \Gamma_{\le0}^i=
 \begin{cases}
 \Gamma^i,&i<0,\\
 \ker(d:\Gamma^0\to\Gamma^1),&i=0,\\
 0,&i>0.
 \end{cases}
\]
Its inclusion in \(\Gamma\) and its projection onto
\(H^0(\Gamma)=A\), with the negative degrees sent to zero,
are multiplicative chain maps. Both are quasi-isomorphisms,
because \(H^n(\Gamma)=0\) for \(n\ne0\).
Extension and restriction of scalars along these maps identify
\(\per(\Gamma)\) with \(\per(A)\). We obtain a
\(k\)-linear triangle equivalence \(\per(T)\simeq\per(A)\).
Lemma~\ref{lem:dg-dual-invariance} transfers the two conditions on
\(DT\) separately to \(DA\), and
Lemma~\ref{lem:dg-triangular-dual} identifies them with the two
conditions on \(DQ\). This proves
\eqref{eq:ordinary-right} and \eqref{eq:ordinary-left}.
\end{proof}

\section{Derived reduction over a discrete valuation ring}\label{sec:dvr}

Let \(O\) be a discrete valuation ring, with uniformizer \(\pi\),
fraction field \(K\), and residue field \(k=O/\pi O\).
Throughout this section \(A\) is a nonzero unital \(O\)-algebra
of finite length over \(O\). In particular, \(\pi^rA=0\) for
some positive integer \(r\), and \(A\) is left and right Artinian.
An \(A\)-module called finite in this section is finitely generated
over \(A\), and hence has finite length over \(O\).
For an \(O\)-module \(M\) and an integer \(a\ge1\), write
\(M[\pi^a]=\{x\in M:\pi^ax=0\}\).
Put \(E=K/O\) and
\[
 D_OM=\Hom_O(M,E)
\]
for an \(O\)-module \(M\). The dual of an \(A\)-module has the
opposite action, and the bimodule action on \(D_OA\) is the one
in \eqref{eq:dual}, with values in \(E\).

\begin{lemma}\label{lem:dvr-dual}
The functor \(D_O\) is an exact duality on finite-length
\(O\)-modules. For the regular modules of \(A\),
\begin{equation}\label{eq:dvr-dimensions}
 \id({}_AA)=\pd_{A^\op}(D_OA),\qquad
 \id(A_A)=\pd_A(D_OA),
\end{equation}
where injective dimensions are taken in the categories of all
modules and the equalities include infinity.
\end{lemma}
\begin{proof}
The \(O\)-module \(E\) is divisible. To check injectivity by
Baer's criterion, write an ideal as \(aO\). A map \(aO\to E\)
extends to \(O\) by choosing \(y\in E\) with \(ay\) equal
to the image of \(a\). Such \(y\) exists by divisibility;
the zero ideal gives the zero map. Hence \(E\) is injective
and \(D_O\) is exact.

Every finite-length \(O\)-module is a finite direct sum of
modules \(O/\pi^sO\), with \(s\ge1\). Its dual summand is
\[
 \Hom_O(O/\pi^sO,E)=E[\pi^s]=\pi^{-s}O/O
 \cong O/\pi^sO.
\]
The evaluation map \(M\to D_OD_OM\) is an isomorphism on
each summand: a nonzero class in \(O/\pi^sO\) is detected
by multiplication into \(\pi^{-s}O/O\), so evaluation is
injective, and both modules have length \(s\). It is therefore
an isomorphism on \(M\), naturally and with its module actions.

For every left \(A\)-module \(X\), including modules not
finite over \(O\), evaluation at the identity gives
\[
 \Hom_A(X,D_OA)\cong\Hom_O(X,E).
\]
Its inverse sends \(\ell\) to
\(x\mapsto(a\mapsto\ell(ax))\). Thus \(D_OA\) is
injective in the full left module category. Replacing \(A\)
by \(A^\op\) proves the right-handed statement.

If \(X\) is a finite left \(A\)-module, dualize a finite
free right-module surjection \(A^t\to D_OX\). Evaluation
then embeds \(X\) into \((D_OA)^t\). Iterating on finite
cokernels gives an injective resolution all of whose terms
are finite. Every finite injective module is a direct summand
of a finite sum of \(D_OA\), and its dual is projective.
Conversely, the dual of a finite projective module is injective.
If \(\id_A X\le d\), dimension shifting makes the \(d\)-th
cosyzygy in this resolution injective: its first Ext against
an arbitrary module is \(\Ext_A^{d+1}(-,X)=0\).
At \(d=0\), the cosyzygy means \(X\) itself. Dualizing
the resulting finite injective resolution gives a projective
resolution of \(D_OX\) of length at most \(d\).
Conversely, a finite projective resolution of \(D_OX\)
dualizes to such an injective resolution of \(X\).
Finite projective resolutions can be chosen with finite
terms, since successive finite free surjections have finite
kernels and the last kernel is projective by dimension shifting.
These arguments prove the two equalities in
\eqref{eq:dvr-dimensions}.
\end{proof}

Lemma~\ref{lem:top} and its proof also apply to finite modules
over \(A\): the proof uses only finite free summands and
split maps. Consequently Lemma~\ref{lem:gap} holds here with
\(D_OA\) in place of \(D_kA\). In particular, two finite
regular injective dimensions of \(A\) are equal.

We specify the derived scalar extension used below.
Choose a nonpositive differential graded \(O\)-algebra
\(R\) and a quasi-isomorphism \(R\to A\), with \(R\)
semi-free over \(O\). Here semi-free means that its graded
algebra is freely generated in successive stages, with the
differential of each new generator in the preceding stage.
One construction begins with a free algebra in degree zero
surjecting onto \(A\), adjoins degree \(-1\) generators to
kill the kernel, and then adjoins successively more negative
generators to kill the remaining negative cohomology.
The resulting complex is free over \(O\) in each degree
and bounded above. It is therefore \(K\)-flat: tensoring
it with an acyclic complex preserves acyclicity.
Set
\begin{equation}\label{eq:dvr-fibre}
 B=k\otimes_O R.
\end{equation}
This is a nonpositive model for \(k\otimes_O^{\mathbf L}A\).
Restriction along \(R\to A\) identifies their derived
module categories. Indeed, extension and restriction are
adjoint; their unit and counit are quasi-isomorphisms on the
regular generators, and hence on semi-free resolutions.

\begin{lemma}\label{lem:dvr-basechange}
Put \(g=\dim_k(A/\pi A)\). The algebra \(B\) is proper,
and
\begin{equation}\label{eq:dvr-cohomology}
 H^0(B)=A/\pi A,\qquad H^{-1}(B)=A[\pi],\qquad
 H^i(B)=0\quad(i\ne-1,0).
\end{equation}
Both displayed cohomology groups have dimension \(g\).
There is a natural isomorphism of \(B\)-bimodules in the
derived category
\begin{equation}\label{eq:dvr-dual-basechange}
 (D_OA)\otimes_O^{\mathbf L}k\simeq D_kB[1].
\end{equation}
Here the left side denotes simultaneous central scalar
extension of the two \(R\)-actions on \(D_OA\).
\end{lemma}
\begin{proof}
The free resolution \([O\xrightarrow{\pi}O]\) of \(k\),
in degrees \(-1,0\), computes the underlying complex of
\(B\) as \([A\xrightarrow{\pi}A]\). This proves
\eqref{eq:dvr-cohomology}. Write the underlying \(O\)-module
of \(A\) as
\(\bigoplus_{j=1}^g O/\pi^{a_j}O\), with \(a_j\ge1\).
Each summand contributes one dimension both to the quotient
by \(\pi\) and to the kernel of \(\pi\), proving the
dimension assertion and properness.

The same elementary divisor decomposition gives a bounded
resolution of \(A\) by finite free \(O\)-modules, so \(A\)
is perfect over \(O\). The exact sequence
\(0\to O\to K\to E\to0\) gives
\[
 D_OA\simeq\mathbf R\Hom_O(A,O)[1].
\]
To see this, \(K\) and \(E\) are injective over \(O\),
\(\Hom_O(A,K)=0\) since \(A\) is torsion, and
\(\mathbf R\Hom_O(A,E)=D_OA\). Applying derived Hom
to that exact sequence therefore yields the displayed
isomorphism, with the shift as written. Naturality in \(A\)
makes it compatible with both actions from multiplication.

For a perfect \(O\)-complex \(U\), the natural evaluation
map gives
\begin{equation}\label{eq:relative-dual-basechange}
 k\otimes_O^{\mathbf L}\mathbf R\Hom_O(U,O)
 \xrightarrow{\ \sim\ }
 \mathbf R\Hom_k(k\otimes_O^{\mathbf L}U,k).
\end{equation}
For a bounded complex of finite free modules this is the
termwise identification between a matrix and its transpose,
and is an isomorphism of complexes. Such a complex represents
every perfect \(U\), proving the assertion. Apply it to
\(U=A\). The comparison is induced by the relative evaluation
pairing, so it is compatible with the left and right regular
actions. More explicitly, compute both actions through \(R\),
and extend the central scalars in the bimodule category; the
acting algebra becomes
\[
 k\otimes_O(R\otimes_O R^\op)
   =B\otimes_k B^\op.
\]
The underlying comparison is \eqref{eq:relative-dual-basechange},
and hence is a quasi-isomorphism of these bimodules. Over \(k\),
ordinary complex duality computes derived Hom into \(k\).
Combining the two comparisons proves
\eqref{eq:dvr-dual-basechange}.

To relate this bimodule extension to one-sided extension,
choose a nonpositive semi-free \(R\)-bimodule resolution
\(V\to D_OA\) over \(O\). Each free bimodule cell is
\(K\)-flat over \(O\) and on each \(R\)-side, since
its other factor is the \(K\)-flat \(O\)-complex \(R\).
The semi-free filtration gives these properties for \(V\).
Thus \(k\otimes_O V\) computes simultaneous central
extension. On forgetting one action it is also, respectively,
\(V\otimes_R B\) or \(B\otimes_R V\), which computes
the corresponding one-sided derived extension.
\end{proof}

\begin{lemma}\label{lem:dvr-reflection}
For a finite right \(A\)-module \(M\), regarded as an
\(R\)-module,
\[
 \pd_{A^\op}M<\infty
 \quad\Longleftrightarrow\quad
 M\otimes_R^{\mathbf L}B\in\per(B).
\]
Its underlying scalar extension is
\(M\otimes_O^{\mathbf L}k\). The analogous statement holds
for left modules.
\end{lemma}
\begin{proof}
A nonpositive semi-free \(R\)-module resolution \(U\to M\) is
\(K\)-flat over \(O\), and
\[
 U\otimes_R B=U\otimes_O k.
\]
Thus derived associativity identifies the stated scalar
extensions. A finite projective \(A\)-module is a summand
of a finite sum of \(A\), and \(A\), viewed over \(R\),
is isomorphic to \(R\). A finite projective resolution
therefore extends to a perfect \(B\)-module.

For the converse, let \(J\) be the Jacobson radical of
\(A\) and put \(S=A/J\). The central ideal \(\pi A\)
is nilpotent, hence contained in \(J\): if \(z\in\pi A\)
and \(a\in A\), the finite geometric series is an inverse
of \(1-az\). There are algebra maps
\[
 B\longrightarrow H^0(B)=A/\pi A\longrightarrow S.
\]
The composite \(R\to B\to S\) is the original action
through \(A\). If \(M\otimes_R^{\mathbf L}B\) is perfect,
then
\begin{equation}\label{eq:dvr-test}
 (M\otimes_R^{\mathbf L}B)\otimes_B^{\mathbf L}S
 \simeq M\otimes_R^{\mathbf L}S
 \simeq M\otimes_A^{\mathbf L}S
\end{equation}
has bounded cohomology. Indeed, tensoring with \(S\)
sends the regular generator \(B\) to the degree-zero module
\(S\), and boundedness is preserved by finite sums, shifts,
cones, and direct summands.

Finite modules over the Artinian ring \(A\) have projective
covers. To describe the lifting step, if \(I\) is a nilpotent
ideal and \(e^2-e=t\in I\), replacing \(e\) by
\(e+(1-2e)t\) puts its idempotency defect in \(I^2\).
Iteration lifts an idempotent modulo \(I\) to an idempotent;
successive lifting in complementary corners gives an orthogonal
set of primitive lifts. Apply this with the nilpotent ideal
\(J\). A finite module's semisimple top is a finite sum of
simple \(S\)-modules. Use their lifted primitive idempotents
and the corresponding finite projective modules to lift
generators of that top.
The resulting map onto the module is surjective by Nakayama's
lemma and induces an isomorphism on tops, so its kernel lies
in the radical of the projective module. Applying this to
successive kernels gives a minimal projective resolution
\(P_\bullet\to M\) with finitely generated terms and
\[
 d(P_i)\subseteq P_{i-1}J\qquad(i\ge1).
\]
All differentials of \(P_\bullet\otimes_A S\) are zero.
Hence \(\Tor_i^A(M,S)=P_i/P_iJ\). A nonzero finite
projective module has nonzero top, again by Nakayama's lemma.
The boundedness in \eqref{eq:dvr-test} therefore forces
\(P_i=0\) for every sufficiently large \(i\). This proves
finite projective dimension. The proof over \(A^\op\)
gives the left-handed assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:dvr-main}]
Apply Lemmas~\ref{lem:dvr-dual}--\ref{lem:dvr-reflection}
to \(D_OA\) on its two sides. Shifts do not affect
perfection, so \eqref{eq:dvr-dual-basechange} gives
\[
\begin{aligned}
 \id({}_AA)<\infty
  &\Longleftrightarrow D_kB\in\per(B),\\
 \id(A_A)<\infty
  &\Longleftrightarrow D_kB\in\per(B^\op).
\end{aligned}
\]
By \eqref{eq:dvr-cohomology}, Theorem~\ref{thm:ordinary}
applies with \(m=g\). It gives an ordinary \(k\)-algebra
\(C\) of dimension \(g^2+2g+1=(g+1)^2\), preserving
the displayed conditions separately. Finally,
\eqref{eq:dimensions} identifies them with the respective
ordinary regular injective dimensions of \(C\).
\end{proof}

\section{Artin algebras and finite prime fields}\label{sec:artin}

\begin{lemma}\label{lem:artin-coefficients}
Let \(A\) be an Artin algebra with local center \(Z\),
maximal ideal \(\mathfrak m\), and residue field
\(k=Z/\mathfrak m\). In equal characteristic, \(A\) is
finite-dimensional over a central coefficient field isomorphic
to \(k\). In unequal characteristic, \(k\) has prime
characteristic \(p\), and there is a central map
\(O\to A\), where \(O\) is a complete discrete valuation
ring with uniformizer \(p\) and residue field \(k\), and
\(A\) has finite length over \(O\).
\end{lemma}
\begin{proof}
Choose a commutative Artinian coefficient ring \(C\) over
which \(A\) is finite. The center \(Z\) is a \(C\)-submodule
of the finite-length module \(A\); hence chains of ideals
of \(Z\), being chains of \(C\)-submodules, stabilize.
Thus \(Z\) is commutative Artinian. The chosen generators
of \(A\) over \(C\) also generate it over \(Z\).

The maximal ideal \(\mathfrak m\) is nilpotent, so \(Z\)
is complete in its \(\mathfrak m\)-adic topology. Cohen's
structure theorem \cite[Theorem~10.160.8]{Stacks} supplies
a coefficient field \(k\to Z\) in equal characteristic.
In unequal characteristic the residue characteristic is a
prime \(p\), and the theorem supplies a complete discrete
valuation ring \(O\) of characteristic zero, with uniformizer
\(p\), together with a map \(O\to Z\) inducing an
isomorphism \(O/pO\to k\). Since the image of \(p\)
lies in the nilpotent ideal \(\mathfrak m\), this map
factors through \(O/p^sO\) for some \(s\ge1\).
The construction applies to every residue field \(k\).

Take \(s\ge1\) with \(\mathfrak m^s=0\).
Each quotient \(\mathfrak m^i/\mathfrak m^{i+1}\),
for \(0\le i<s\), is a finite-dimensional \(k\)-vector
space. In equal characteristic this finite filtration shows
that \(Z\), and therefore \(A\), is finite-dimensional
over its coefficient field. In unequal characteristic it
is a filtration with finite-length \(O\)-factors, since
the \(O\)-action on every quotient factors through
\(O/pO=k\). Thus \(Z\) has finite length over \(O\).
A finite \(Z\)-module is a quotient of a finite direct
sum of copies of \(Z\), so \(A\) has finite \(O\)-length
as well. The map into \(Z\) makes the \(O\)-action central.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:artin}]
Let \(A\) be an Artin algebra with
\(\id({}_AA)<\infty\) and \(\id(A_A)=\infty\).
As in the preceding proof, its center is commutative
Artinian and \(A\) is finite over it. Write
\[
 Z(A)=Z_1\times\cdots\times Z_t,
 \qquad A=A_1\times\cdots\times A_t,
\]
using the corresponding central orthogonal idempotents.
Each \(Z_i=Z(A_i)\) is local. Every module is the direct
sum of its finitely many idempotent components. Hom groups,
exact sequences, and injectivity are componentwise, so
\begin{equation}\label{eq:central-factors}
 \id({}_AA)=\max_i\id({}_{A_i}A_i),\qquad
 \id(A_A)=\max_i\id((A_i)_{A_i}).
\end{equation}
For example, componentwise injective resolutions give one
inequality in each formula, and restriction of an injective
resolution to a component gives the reverse inequality.
Consequently some factor \(A_i\) has finite left and
infinite right regular injective dimension. Replace \(A\)
by this factor, and write \(k\) for its central residue field.

Apply Lemma~\ref{lem:artin-coefficients}. In equal
characteristic, \(A\) is already a finite-dimensional
\(k\)-algebra with the required asymmetry. In unequal
characteristic, Theorem~\ref{thm:dvr-main} gives an ordinary
finite-dimensional \(k\)-algebra with finite left and
infinite right regular injective dimension. In either
case Theorem~\ref{thm:main} gives a counterexample over
a finite field \(F\). Restricting scalars to the prime
field of \(F\) preserves its underlying ring, so it
preserves the two regular injective dimensions. If
\(\operatorname{char}k=p>0\), both the derived reduction
and the field specialization retain this characteristic.
This proves the asserted construction and its fixed-prime
clause. Opposite algebras give the other orientation.

Every finite ring is an Artin algebra over its finite
central prime subring, and every finite-dimensional field
algebra is an Artin algebra. Thus (1) implies (2) and (3).
Every finite-dimensional \(\Fp\)-algebra is both a finite
ring and a finite-dimensional field algebra, so either
(2) or (3) implies (4). The construction above proves
the contrapositive of (4) implying (1). All four statements
are therefore equivalent.
\end{proof}

The same coefficient reduction also completes the equality
of two finite regular injective dimensions for an arbitrary
Artin algebra. On each local-center factor, use
\eqref{eq:dimensions} and Lemma~\ref{lem:gap} in equal
characteristic, or \eqref{eq:dvr-dimensions} and the
finite-module version of that lemma in unequal
characteristic. The two dimensions of each factor are
equal, and taking maxima in \eqref{eq:central-factors}
gives the equality for \(A\).

A semidecision procedure for failure is an algorithm which
halts with a counterexample if the conjecture fails and
never outputs a counterexample if it holds; termination
is required only in the former case.

\begin{corollary}\label{cor:artin-algorithm}
Failure of the Gorenstein symmetry conjecture for Artin
algebras is semidecidable by enumerating algebras over
finite prime fields.
\end{corollary}
\begin{proof}
Enumerate triples \((p,n,d)\), where \(p\) is prime,
\(n\ge1\), and \(d\ge0\), so that each triple is
eventually reached. For each triple, enumerate all
multiplication tables on \(\Fp^n\) with the first basis
vector as identity. Associativity and the unit laws are
finite equations over \(\Fp\), hence decidable.
Every nonzero finite-dimensional unital \(\Fp\)-algebra
occurs, since its identity extends to a vector-space basis.

For each algebra \(A\) obtained, form both module
structures on \(D_{\Fp}A\) using \eqref{eq:dual}.
For a finite left module \(M\) with basis
\(m_1,\ldots,m_t\), the map
\[
 A^t\longrightarrow M,\qquad
 (a_i)\longmapsto\sum_i a_im_i
\]
is a surjection. Its kernel and the induced action
matrices are computed by finite linear algebra.
Set \(\Omega^0M=M\) and repeat this operation to compute
\(\Omega^dM\). Dimension shifting gives, for every
module \(X\),
\[
 \Ext_A^1(\Omega^dM,X)=\Ext_A^{d+1}(M,X).
\]
Consequently \(\pd_A M\le d\) if and only if
\(\Omega^dM\) is projective. To test a finite module
\(U\) for projectivity, form the displayed free
surjection \(q:A^{\dim_{\Fp}U}\to U\). It splits
if and only if there is an \(A\)-linear map
\(s:U\to A^{\dim_{\Fp}U}\) with \(qs=1_U\).
Linearity over \(A\) and the equation \(qs=1_U\)
are a finite system of linear equations over \(\Fp\).
For the zero module, the zero section suffices.
Use the same computation over \(A^\op\) for right modules.

Halt when exactly one of the two dual modules has
projective dimension at most \(d\). By
\eqref{eq:dimensions} and Lemma~\ref{lem:gap}, the
corresponding regular injective dimension is finite
and the opposite one is infinite. Hence every output
is a counterexample. If an Artin counterexample exists,
Theorem~\ref{thm:artin} supplies one over some \(\Fp\).
Its table and a suitable bound \(d\) occur in the
enumeration, proving termination in that case.
\end{proof}

\end{document}